\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=27mm,bottom=27mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\definecolor{ink}{RGB}{22,50,74}
\definecolor{teal}{RGB}{0,92,89}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,pdfauthor={Dr Raj Kadiwar},pdfsubject={Preprint. Version 1, 2 January 2027.},pdftitle={Which primes distinguish integral cochains of abelian torsors?}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\mathbf G}
\newcommand{\OO}{\mathcal O}
\newcommand{\Et}{\mathrm{\acute et}}

\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\unit}{\mathbf 1}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Lt}{\otimes^{\mathbf L}}
\newcommand{\RG}{R\Gamma}
\newcommand{\La}{\mathcal L}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-27.15pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Which primes distinguish integral\\cochains of abelian torsors?\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}
Two smooth proper varieties can have equivalent integral cochain algebras for every proper selection of \(r\) coefficient primes, yet inequivalent two-term complexes when all \(r\) are tested. Here \(r\) can be any even positive integer. More generally we realize the projections of any binary linear space containing the constant sign. The obstruction comes from requiring a single integral Betti map to respect several finite Galois extensions in the derived category. We prove the converse with actual homotopies on all retained comparisons. In particular it persists as an equivalence criterion when the local gauge vertices and their Hodge comparisons are kept, under the realization hypotheses stated below. For torsors of order \(143\) under \(y^2=x^3-x\), two finite coefficient levels with real Betti already distinguish sixty classes. Inverting the unrelated coefficient \(2\) identifies all sixty.
\end{abstract}

\section{One integral map at several primes}\label{main}

Consider the problem of comparing the cochains of two varieties, using the same map of integral Betti complexes at every prime. If the map on the common vertices is fixed, compatible lifts on the individual branches assemble. The existence of a common choice is a different question. For example, two finite tests on torsors under \(y^2=x^3-x\) can require opposite signs on a single integral matrix. We will make every prime in a long list necessary for detecting an incompatibility.

\paragraph{A geometric comparison.}
ULAM.AI \cite[Thm.~10.6]{UlamDec} already uses a single integral
Betti object and a monoidal homotopy pullback for good-prime Frobenius
actions with finite coefficients. The paths for maps are part of this comparison.
Here the lisse complexes retain derived Galois extensions. They can impose
incompatible conditions on the Betti map even when the geometric
Frobenius branches alone do not distinguish the objects.

Indeed, in that geometric comparison a torsor in our families and its
abelian scheme have equivalent cochains. Choose a complex origin.
At each good prime choose a residue-field point by Lang's theorem
\cite[Thm.~5.12.19(a)]{LangRef}. It trivializes the special fibre
equivariantly for Frobenius. Lift it by smoothness over the strictly
henselian specialization trait. Smooth proper base change, for coefficients
of order prime to the residue characteristic, compares the resulting
geometric generic map with the special-fibre map. On the geometric
generic fibre the finite orders are invertible in characteristic zero.
Use \cite[Exp.~XVI, Cor.~1.6 and Thm.~4.1]{BaseSGA}.
Over the complex numbers the two trivializations differ by a translation.
A path to the identity in the connected complex group gives a homotopy
on cochain algebras. The choices work branch by branch since there are
no additional faces between the branches. This statement concerns the
geometric values in Theorem~10.6, with no identification asserted for
universal values in Theorem~10.2.

\paragraph{Common lattices and simultaneous tests.}
A common integral lattice and compatible maps already occur in
Le Blanc's formal-disc theory \cite[Def.~4.2, Thm.~4.3 and \S\S23--24]{LeBI}.
The finite-support descent data there include local Wach modules and
commuting lifts of the other prime actions.
The related theory of arithmetic differentials \cite{LeBII} concerns
additional geometric data.
Duchet-Annez's finite graph problem \cite[\S\S4.5--4.7]{DAGraph}
exhibits a least simultaneous rational rank exceeding the pairwise requirements.
The invariant there is rank. The matched-bundle description
\cite[Thm.~1.1]{DATuple} also places local lattices and flags on
a common rational space with an integral group.
In particular the need to use one map at several primes
is already a linear phenomenon. These comparisons do not identify the
categories or transfer existence and descent theorems between them.

Our tests concern geometric cochains of abelian torsors.
Equal graded pieces can leave a nonzero boundary in the first extension.
The negative test uses this boundary with its Galois action. The positive
test must provide maps of the cochain algebras and comparison paths.
A pattern of projections in linear data alone supplies neither geometric
realization nor these positive maps.

Work over \(S=\Spec\Z[1/N]\). Write \(C(X)\) for cochains with the comparisons in \sect{diagram}. The classical diagram has integral Betti cochains with conjugation, filtered de Rham cochains, the complex comparison and all lisse towers with their geometric comparisons. The enlarged diagram includes a perfect \(F\)-gauge at every good diagonal and its two comparisons. In \(\La[I]\) keep the lisse towers for an arbitrary set \(I\) of primes and discard the other lisse towers and their incident edges. All remaining vertices and comparisons stay intact, even the gauge at a good prime whose lisse tower has disappeared. Put \(D_1(X)=\tau_{[0,1]} C(X)\), retaining the extension between the two degrees.

\begin{theorem}[Projection criterion]\label{projection}
Let \(r\ge1\) and let \(H\subset\F_2^r\) be a linear subspace containing \(\unit=(1,\ldots,1)\). There exist a single \(S\), an abelian scheme \(A/S\), distinct odd primes \(p_1,\ldots,p_r\nmid N\), and smooth proper \(A\)-torsors \(X_a\) indexed by \(a\in\F_2^r\) with the following property. For every set \(I\) of coefficient primes put \(J=\{i:p_i\in I\}\). In \(\La[I]\) the following are equivalent.
\begin{enumerate}
\item \(D_1(X_a)\) and \(D_1(X_b)\) are equivalent as complexes.
\item \(C(X_a)\) and \(C(X_b)\) are equivalent as complexes.
\item \(C(X_a)\) and \(C(X_b)\) are equivalent as commutative algebras.
\item The difference of the labels satisfies
\begin{equation}\label{condition}
                        (b-a)|_J\in H|_J ,
\end{equation}
where the right hand side is the coordinate projection of \(H\).
\end{enumerate}
The assertions hold on the classical diagram. On the enlarged diagram the criterion for entire complexes and algebras assumes (A) of \sect{input}. The full statement there assumes (A) and (V). The same test holds after arbitrary further geometric shrinking with both infinite points kept. On the full diagram the relation also equals isomorphism over \(S\) of the underlying schemes without chosen action. All the graded cohomology algebras are isomorphic, and one integer can be inverted to make all the cochains equivalent.
\end{theorem}

The construction is independent of \(I\), which may be empty or infinite. The maps witnessing equivalence may depend on \(I\). For even \(r\ge2\) use \(H=\ker(\sum_i x_i)\). There are two full classes, since \(H\) has index two. Its projection to any proper subset is surjective, by filling a missing bit to achieve even parity. Hence deleting any one of the \(r\) selected towers suffices to merge the two classes, even with every unselected tower retained. This also gives equivalence on each member of the cover by the true coefficient opens omitting one selected prime. No matching data on their intersections are supplied.

For \(H=\F_2\unit\) we may take \(A=E\), the elliptic curve \(y^2=x^3-x\). There are \(2^{r-1}\) full classes and a single class on every singleton selection. Already for \(r=2\) this distinguishes a simultaneous test from the two individual tests. Section~\ref{explicit} gives a concrete family over one specified open.

\paragraph{Where the assertions enter.}
The calculation of units and torsors occupies Sections~\ref{arithmetic} and~\ref{torsors}. The lower bound in \sect{detection} uses only classical data and the finite first-extension theorem of Petrov and Skorobogatov. Section~\ref{construction} constructs the maps, including their paths as algebra maps. In the main projection theorem one can even use actual local isomorphisms at every gauge. Section~\ref{cancel} gives a cancellation application. We separate the hypotheses on the realization functor from the arithmetic argument throughout.

\section{The retained diagram}\label{diagram}

Let \(R=\Z[1/N]\). All tensors, actions, mapping spaces, limits, restrictions and completions are derived. A commutative algebra means an \(E_\infty\) algebra in the symmetric monoidal category under discussion. We use cohomological indexing. The notation \(h^j\) refers to a single cohomology degree of a complex, whenever it is compatible with the indicated restrictions.

\subsection{Vertices and edges}

On a smooth proper \(X/S\) use the following classical vertices.
\begin{itemize}
\item \(D_X\) is the graded perfect complex over \(R[t]\) given by the Rees construction on algebraic de Rham cochains. The internal degree of \(t\) is \(-1\). Weight \(j\) is \(\RG(X,\Omega^{\ge j}_{X/S})\) for the stupid filtration, with the natural inclusions. This grading is separate from cohomological degree.
\item \(B_X=C^*(X(\C),\Z)\) is a perfect integral complex with the linear action of \(C_2=\Gal(\C/\R)\). Perfection is tested after forgetting the action, also at \(2\).
\item For \(\ell\in I\) let \(K_{\ell,X}\) be the tower of derived direct images of \(\Lambda_{\ell,e}=\Z/\ell^e\) along \(X_{S[1/\ell]}\to S[1/\ell]\) on the small \'etale site. A tower consists of locally perfect lisse complexes with compatible derived changes to smaller levels and uniformly bounded Tor amplitude at that prime.
\end{itemize}
Use the complex period \(D_X|_{t=1}\Lt\C\simeq B_X\Lt\C\) with semilinear conjugation, acting on the scalars and on the Betti factor. Use also the equivalences of \(B_X\Lt\Lambda_{\ell,e}\) with the geometric stalks at \(\Spec\C\) of \(K_{\ell,X}\), equivariant for complex conjugation and compatible through the tower. The comparison maps are the usual functorial ones. For the complex period use analytification, coherent comparison and the Poincar\'e lemma. At finite levels use the comparison of \'etale with analytic cohomology and of analytic constant-sheaf with singular cochains. These comparisons carry the algebra structures. Indeed the comparison functors on coefficients are monoidal and the maps to derived sections come from the unit and restriction, with the de Rham resolution a map of algebras. Smooth proper base change gives the stalks. See \cite{Groth,Etale}.

In the conditional enlargement we require, for each \(p\nmid N\) regardless of \(I\), a perfect \(F\)-gauge \(P_{p,X}\) on the syntomic stack \(Y_p^{\rm Syn}\) of \(Y_p=\Spf\Z_p\). This is the perfect direct image of the unit for the \(p\)-adic completion of \(X_{\Z_p}\) on syntomic stacks. The two functors out of this vertex are the following.
\begin{itemize}
\item Hodge-filtered de Rham restriction to the \(p\)-completed graded line, compared with the \(p\)-completion of \(D_X\). The line is the quotient of the completed affine line of weight \(-1\) by \(\G_m\).
\item Prismatic restriction, Laurent extension and the Laurent \(F\)-crystal equivalence \cite[Cor.~3.7]{BSF}. If \(p\in I\) compare this with \(K_{p,X}\) at \(\Q_p\), using finite lisse pullback to the analytic point \(\operatorname{Spa}(\Q_p,\Z_p)\) and the compatible tower. If \(p\notin I\), omit this edge.
\end{itemize}

Schematically the graph before deletion is
\[
 \begin{array}{ccccc}
     & K_p &\longleftrightarrow& P_p & \quad (p\nmid N)\\[-2pt]
     & \updownarrow && \updownarrow &\\[-2pt]
  K_\ell\ \longleftrightarrow & B &\longleftrightarrow & D &
 \end{array}
\]
with the upper branch repeated for every good \(p\) and the left branch for every \(\ell\mid N\). Each double arrow denotes two functors into an edge category together with a specified equivalence of the images. In particular the drawing prescribes no two-dimensional face.

The ambient category is the limit of these spans. A morphism is a single tuple of vertex maps with a path comparing the two induced composites at every edge. This is the mapping-space limit in the category of complexes, or in commutative algebras when those are under discussion. Indeed algebra objects in a limit of symmetric monoidal categories with monoidal functors are computed by the same limit, by the description with operations and their coherences. Equivalences are tested at each vertex. In particular the space of lifts over fixed common maps with a fixed period path is a product of the respective branch spaces.

\subsection{Which deletion is meant?}

A geometric shrinking inverts more primes in \(R\), pulls back the towers and removes just the missing gauges and their incident edges. Betti stays integral. Even a removed geometric prime still has its generic lisse tower if selected. By contrast, passing to the coefficient open omitting the prime \(s\) inverts \(s\) on \emph{both} common vertices and drops \(K_s\) and \(P_s\) if present. One can first discard the lisse tower as in \(\La[I]\), then remove the extra gauge and localize the common vertices. These operations have different effects in \sect{explicit}. We keep the infinite comparisons unless a smaller test is explicitly specified.

\subsection{The precise realization input}\label{input}

The classical diagram requires no syntomic comparison assumption.
For the enlargement we state two local hypotheses. They concern the
abelian schemes and torsors used here, their products, the point and
the morphisms used in the proofs. Include the base changes to \(\mathbf Z_p\)
at good primes and morphisms over this ring, including translations by
integral points. Use the same data on further geometric restrictions
at surviving places.

\paragraph{(A) Algebra comparisons.}
On each such completion the specified direct image of the unit is
perfect and gives a contravariant functor \(X\mapsto P_{p,X}\) to
commutative algebra objects in perfect \(F\)-gauges, taking the point
to the unit. Require natural equivalences of commutative algebra
functors from its restrictions to the completed filtered de Rham
cochains and the compatible integral lisse cochains of the local
generic fibre. Use the weightwise completed Rees object on the filtered
side. On the lisse side compare at every \(\mathbf Z/p^e\), with
derived change of coefficients and the full \(G_{\mathbf Q_p}\)-action.
For schemes over \(S\), identify these targets with the specified base
changes of \(D_X\) and \(K_{p,X}\) by functorial base change.
Use these comparisons even if a lisse tower is subsequently forgotten.
Naturality includes paths for local maps and coherence for composition.
An abstract Laurent equivalence alone gives no such identification
of this direct image.

\paragraph{(V) Vector degrees.}
The perfect gauges in (A) have bounded vector bundle cohomology.
Require the ordinary cohomology and truncation diagrams on the
charts to descend to perfect gauges. On these objects and their finite
tensor products both restrictions carry those diagrams to the corresponding
cohomology and truncation diagrams of the targets, compatibly with the
comparisons and derived base changes in (A). In particular the Laurent
degrees are the integral lisse degrees. Use the usual tensor products
and exterior powers of vector bundles. Laurent realization on vector
bundles is faithful and reflects isomorphisms. We assume no faithfulness
on arbitrary perfect objects.

For entire complexes and commutative algebras the projection criterion
uses (A) alone. Its lower bound uses the classical diagram. For the extra
vertices the positive construction uses the local isomorphisms below
and their naturality. The auxiliary comparisons of composites take
place in classical targets. Truncations, graded assertions, tensor and
direct sum cancellation, and localization via the cohomology filtration
use both (A) and (V) on the enlarged diagram. No general smooth proper
realization theorem is asserted here.

\subsection{Cohomology for the schemes used here}

Every geometric fibre of every group we need is a power of an elliptic curve. We record some details to address integral base change and the prime \(2\).

\begin{lemma}\label{degrees}
Let \(X\) be one of these abelian torsors, of relative dimension \(g\). Its degrees are locally free, with compatible scalar change at the classical vertices. The projection to the group factor in the pullback along the action \(X\times A\to X\) identifies \(h^1 C(X)\) with \(h^1 C(A)\). The cohomology algebra is exterior on this degree. An equivariant morphism with linear part \(u\) acts on this degree by \(u^*\). The same statements hold at the gauge vertices with the inputs above.
\end{lemma}
\begin{proof}
After a geometric choice of origin the Betti calculation is that of a torus. Translations are homotopic to the identity. The assertions on the lisse towers follow on geometric stalks, with the finite-level changes of coefficients, by comparison and smooth proper base change. The action description avoids any choice of origin on the base.

On a geometric Hodge fibre use an origin and the product of elliptic curves. For one elliptic curve the two degree-one lines are \(H^1(\OO)\) and the invariant differentials. Their pairing to \(H^1(\Omega^1)\) is perfect, and each has square zero by dimension. Coherent K\"unneth gives the exterior calculation in every characteristic, with
\[
        \dim H^a(\Omega^j)=\binom ga\binom gj .
\]
It also gives the K\"unneth isomorphism at \(t=0\). Every degree-one class is primitive for addition, as seen by restricting to each factor. This proves the assertion about the action on those fibres.

The Rees complex is perfect since the finite filtered steps are perfect over \(R\) by smooth properness, and one can build the Rees object from weight shifts of their successive quotients. Over each local discrete valuation ring of \(R\), cancel the unit entries in a bounded graded free representative at the homogeneous maximal ideal \((p,t)\). Graded projectives here are graded free by lifting a homogeneous basis modulo \((p,t)\) and graded Nakayama. In degree \(j\) the remaining term has rank \(\binom{2g}j\) by the Hodge fibre calculation. This is the generic cohomology rank by inverting \(t\) and using the complex comparison. Thus all differentials in this representative are zero over the fraction field of the polynomial ring and hence over the ring itself. The same argument applies over \(\Q[t]\). This proves the required local projectivity and base change, including at the completed charts. In particular squares of degree-one classes vanish integrally by torsion freeness and graded commutativity. The exterior and action maps are isomorphisms by the tests at \(t=0\). Naturality of the action gives the formula for \(u\). The same rank calculation at \(t=1\) gives the asserted freeness for the de Rham cohomology of the lift.

At the gauges one can now test the K\"unneth, action and exterior maps on vector degrees by Laurent realization. To see alternation integrally, test the cup product on the kernel of the quotient to the exterior power, a subbundle, including when \(p=2\). Faithfulness gives the vanishing and reflection gives the exterior isomorphism. The K\"unneth map itself is cup of the two pullbacks. On vector degrees its source has the ordinary tensor decomposition by local splitting. All these constructions respect the comparisons. In particular the ordinary truncations of the local complexes glue and are functorial, without putting a global \(t\)-structure on the entire limit category.
\end{proof}

\section{Prescribing simultaneous residues}\label{arithmetic}

We first build the group \(A\) and its allowed linear parts. Put \(E:y^2=x^3-x\). For the repetition space \(H=\F_2\unit\) take \(A=E\), \(K=\Q\), \(O=\Z\). For the general case choose an odd prime \(d\) with \((d-1)/2\ge\dim H\). Put
\[
           K=\Q(\zeta_d),\qquad O=\Z[\zeta_d].
\]
Choose a cyclic degree-\(d\) extension \(F/\Q\), for example inside a cyclotomic extension of prime conductor congruent to \(1\bmod d\). Form
\[
       A=\ker\!\left(\operatorname{Res}_{F/\Q} E_F
                           \xrightarrow{\ \mathrm{sum}\ }E\right).
\]
This is a cyclic twist as in \cite[\S5]{MRS}. Over \(F\) it is the sum kernel on \(d\) copies of \(E\), isomorphic to \(E^{d-1}\) by solving for the last coordinate. It extends by finite \'etale descent away from \(2\) and the discriminant of \(F\).

\begin{lemma}\label{centralizer}
We have \(\End_{\Q} A=O\) integrally. The action extends over the indicated open. At a prime \(p\) split completely in \(K\), the geometric \(A[p]\) is free of rank two over \(O/pO\).
\end{lemma}
\begin{proof}
The field \(F\) is totally real since it has odd Galois degree. An \(F\)-endomorphism of \(E\) has real differential scalar, preserving the period lattice in \(\C\). A real scalar has scalar matrix on the real plane in every real basis, so it must be an integer. The differential is faithful by complex uniformization. This also gives the repetition case.

By descent the ring of endomorphisms of the sum kernel is the centralizer of the cyclic permutation on the integral augmentation lattice \(M\). With generator \(\sigma\) of \(C_d\),
\[
 M=(\sigma-1)\Z[C_d]\simeq
       \Z[C_d]/(1+\cdots+\sigma^{d-1})\simeq O .
\]
Endomorphisms of this cyclic module are precisely multiplications by \(O\). This action is defined on the model by the cyclic permutation. On geometric \(p\)-torsion the product coordinates give \((M/pM)\otimes_{\F_p} E[p]\), as required.
\end{proof}

Write \(U=O^\times\). The unit theorem \cite[Thm.~5.1]{ANT} gives \(\dim_{\F_2}(U/U^2)=(d-1)/2\) in the cyclotomic case. The free rank is \((d-3)/2\) and the roots of unity add one. For \(O=\Z\) the dimension is one. In both cases \(-1\) is a nonsquare. In the cyclotomic case this follows from \([\Q(\zeta_{4d}):K]=2\). Choose a surjection
\[
                         \chi:U/U^2\longrightarrow H
                        \quad\text{with }\chi(-1)=\unit .
\]
Write \(\chi_i\) for its coordinates, taking values in the additive group \(\F_2\).

\begin{lemma}[Exact signs]\label{characters}
There are distinct odd good primes \(p_i\) split completely in \(K\), and primes \(\mathfrak p_i\mid p_i\) of \(O\), with the following property for every subset \(J\) of the indices and every \(z\in\F_2^r\).
\begin{equation}\label{signs}
 \exists u\in U,\quad u\equiv(-1)^{z_i}\pmod{\mathfrak p_i}\ (i\in J)
                   \quad\Longleftrightarrow\quad z|_J\in H|_J .
\end{equation}
We may avoid any prescribed finite set.
\end{lemma}
\begin{proof}
The map \(U/U^2\to K^\times/K^{\times2}\) is injective because a square root of a unit in the field and its reciprocal are integral. The finite extension \(K(\sqrt U)\) is Galois over \(\Q\) since \(U\) is stable. Its group over \(K\) is the full character space of \(U/U^2\). Indeed the sign action embeds the group into that space and a proper image would fix a square root of a nonsquare unit. Apply Chebotarev \cite[V, Thm.~3.23]{CFT} over \(\Q\) to the conjugacy class of each \(\chi_i\), choosing a place with that element itself as Frobenius. Its restriction to \(K\) is trivial. Reduction on square roots gives the quadratic character \(\chi_i\) at the corresponding degree-one place. In particular \(p_i\equiv3\bmod4\) because \(\chi_i(-1)=1\).

Necessity in \eqref{signs} follows by taking quadratic characters. Conversely choose a unit with the desired characters on \(J\) and raise it to
\(\prod_{i\in J}\big((p_i-1)/2\big)\), where the product is of the individual half-orders. This is an odd multiple of each half-order. Euler's criterion therefore gives the exact prescribed residues. For \(J=\varnothing\) one may take \(1\).
\end{proof}

\section{One auxiliary place for all the torsors}\label{torsors}

For an abelian variety \(A/\Q\) write \(A^t\) for its dual. A finite \(p\)-Selmer condition means the local image of the connecting map
\(A(\Q_v)/p\to H^1(\Q_v,A[p])\). The ordinary Selmer group imposes it everywhere. We will need control of all places other than one.

\begin{lemma}[One relaxation]\label{relaxation}
Let \(p\) be odd and let \(q\ne p\) be a good prime. Suppose the localization of \(\Sel_p(A^t/\Q)\) in \(H^1(\Q_q,A^t[p])\) vanishes. Then every element of \(H^1(\Q_q,A)[p]\) lifts to a class in \(H^1(\Q,A)[p]\) trivial at every other place. If \(\Sel_p(A/\Q)=0\) as well, the lift with these conditions is unique.
\end{lemma}
\begin{proof}
At every good place away from \(p\), the Kummer condition is unramified. Indeed division by \(p\) there is finite \'etale, every point extends by properness, and the unramified group is exhausted by the Kummer image on the residue field by Lang's theorem.

Take a finite set \(\Sigma\) containing \(p,q,\infty\) and all the bad primes. In the sums over \(\Sigma\) of the finite local \(H^1\)'s for \(A[p]\) and \(A^t[p]\), let \(L,L'\) be the images of the respective global \(H^1\)'s unramified outside \(\Sigma\). Local duality and Poitou--Tate give a perfect pairing in which \(L^\perp=L'\), since the coefficient modules are dual under the Weil pairing and their order is invertible off \(\Sigma\). See \cite[I.2.3, I.3.1--2, I.4.10(b)]{ADT}. At infinity the indicated groups vanish by oddness. The two local Kummer conditions annihilate each other exactly. This is the compatibility of the finite pairing with the point--torsor pairing for dual abelian varieties. The pairing with the boundary of a point is the pairing of that point with the image in the torsor group, up to the harmless common sign. See also \cite[\S5]{Creutz}.

Let \(K_0\subset K_1\) be the direct sums of the local conditions before and after allowing all classes at \(q\). In \(K_0^\perp/K_1^\perp\), the annihilator of the image of \(L\cap K_1\) in \(K_1/K_0\) is the image of \(L'\cap K_0^\perp\). Indeed
\[
 (L\cap K_1)^\perp\cap K_0^\perp
   =(L'+K_1^\perp)\cap K_0^\perp
   =(L'\cap K_0^\perp)+K_1^\perp .
\]
The last image is exactly the localization of the dual ordinary Selmer group, hence zero. The whole quotient \(K_1/K_0=H^1(\Q_q,A)[p]\) lifts. Passage to the global torsor group proves existence. A difference of two lifts is locally trivial everywhere and its Kummer preimages belong to the ordinary Selmer group. This proves uniqueness under the extra hypothesis.
\end{proof}

\begin{proposition}\label{classes}
For the data of \sect{arithmetic} there is a common good prime \(q\) away from the \(p_i\) and there are classes \(\alpha_i\in H^1(\Q,A)[p_i]\) trivial away from \(q\), whose local and global annihilators in \(O\) are both \(\mathfrak p_i\).
\end{proposition}
\begin{proof}
Take a finite Galois extension trivializing all \(A[p_i]\), \(A^t[p_i]\), the \(p_i\)-th roots of unity and fixed cocycle representatives of all the finite groups \(\Sel_{p_i}(A^t/\Q)\). For the last condition use the finite affine action attached to each cocycle. Finiteness of these Selmer groups follows already from the finite global groups with the finite ramification set above. Choose a common good \(q\) splitting completely in this extension by Chebotarev. In particular all the required dual localizations vanish.

For \(p=p_i\) we have \(O/pO\)-linear identifications
\begin{equation}\label{tame}
 H^1(\Q_q,A)[p]\simeq
    H^1(\Q_q,A[p])/H^1_{\rm nr}(\Q_q,A[p])\simeq A[p](-1).
\end{equation}
For the last step use inertia restriction, cohomological dimension one of the finite residue field and the \(p\)-part of tame inertia. Frobenius acts trivially on \(A[p]\) and \(q\equiv1\bmod p\), so the entire displayed twist is invariant. By Lemma~\ref{centralizer} choose a nonzero vector in its \(\mathfrak p_i\)-factor. Lift by Lemma~\ref{relaxation} and apply the residue idempotent of \(O/pO\) for this factor to the lift. This is an action by an actual endomorphism modulo \(p\) and fixes the chosen local vector. The annihilator is now exactly \(\mathfrak p_i\), locally and globally.
\end{proof}

\subsection{Passing to smooth proper models}

Remove \(q\) and the primes required for the abelian scheme, leaving all \(p_i\) in \(S\). For an abelian scheme over this open the map
\[
 H^1_{\Et}(S,A)\longrightarrow H^1(\Q,A)
\]
is injective and its image consists of the classes locally trivial at the finite places of \(S\). Indeed the N\'eron mapping property \cite[Ch.~1, \S2]{BLR} gives \(A=j_*A_{\Q}\) on the small \'etale site for the generic inclusion \(j\). The low-degree Leray sequence gives injectivity and the test over the fraction fields of the strict henselizations. A point on a smooth variety over \(\Q_v\) implies a point over the henselian fraction field. Use \'etale coordinates near the point and choose nearby coordinates in the dense henselian field. A nearby lift over the completion is separably algebraic over the henselian field, hence belongs to it. Indeed, approximate a simple root of its minimal polynomial in the henselian field closely enough for Hensel's lemma to supply a root closer than the distance to any other root. This proves sufficiency of the local test. Conversely a torsor over \(S\) has points over each \(\Z_v\) by Lang's theorem and smooth lifting.

For representability in this argument, any such sheaf torsor has torsion class by the injection and finite splitting at the generic point. Trivializing its pushout by a killing integer \(h>0\) gives an \(h\)-equivariant map to \(A\), finite locally free by \'etale descent from multiplication by \(h\). Affine descent represents the torsor by a scheme. It is smooth proper with geometrically connected fibres by local triviality. This argument allows \(h\) divisible by a residue characteristic of \(S\).

Define the family in Theorem~\ref{projection} by
\begin{equation}\label{signed}
          [X_a]=\sum_{i=1}^r(-1)^{a_i}\alpha_i,\qquad
                         n=\prod_{i=1}^r p_i .
\end{equation}
Each has exact order \(n\), by its localization at \(q\). We will use repeatedly that a morphism of torsors equivariant for an endomorphism \(v\) exists precisely when \(v_*[X_a]=[X_b]\). This is the universal property of the pushout torsor, since an equivariant map with identity linear part is an isomorphism.

\section{Detection by the first extension}\label{detection}

The arithmetic place \(q\) was removed from the model. Every retained lisse tower still restricts through \(\Spec\Q\) to \(\Spec\Q_q\). We use just one finite level there, which can depend on the coefficient prime.

\begin{lemma}[Finite transgression]\label{boundary}
Let \(k\) be a characteristic-zero field, \(X\) a torsor under an abelian variety \(A/k\), \(s>0\) and \(\Lambda=\Z/s\). Write \(G_k=\Gal(\bar k/k)\). The first triangle of the geometric complex is
\[
 \Lambda\longrightarrow
 \tau_{[0,1]}\RG_{\Et}(X_{\bar k},\Lambda)
 \longrightarrow A[s]^\vee[-1]\xrightarrow{\partial_X}\Lambda[1],
 \qquad A[s]^\vee=\Hom_\Lambda(A[s],\Lambda).
\]
Under the natural identification
\begin{equation}\label{exttwo}
  \Ext^2_{G_k,\Lambda}(A[s]^\vee,\Lambda)
                 \simeq H^2(k,A[s]),
\end{equation}
the extension is the Kummer boundary \(\beta_s([X])\) for multiplication by \(s\), with the convention of \cite[Thm.~5.1]{PS}.
\end{lemma}
\begin{proof}
This is the abelian case of that theorem, which treats torsors under semiabelian varieties over fields with \(s\) invertible. It identifies the class of the actual truncation in the derived category of discrete Galois modules. Concretely \(A[s]\) is finite free over \(\Lambda\), giving \eqref{exttwo} by duality. Tensoring the boundary with \(A[s]\) and evaluating on its identity endomorphism gives the transgression of the geometric multiplication cover. After choosing an origin of \(X_{\bar k}\), lifts through multiplication by \(s\) of the translation cocycle give the obstruction to descent of that cover. This is the Kummer boundary. A simultaneous change of the boundary sign convention has no effect below. For the related abelianized fundamental group extension see \cite[Prop.~2.2]{HS}.
\end{proof}

For \(k=\Q_q\) and \(p=p_i\), local duality implies that the \(p\)-primary subgroup of \(H^1(k,A)\) is finite. Indeed \(A^t(k)\) has a pro-\(q\) open subgroup of finite index, so its \(p\)-completion is finite. Choose \(s=p^e\) killing the primary subgroup. Then \(\beta_s\) is injective on that subgroup and kills the other primary parts. Its kernel is \(sH^1(k,A)\), and the torsor group is torsion. Splitting the first torsion level at \(q\) in \sect{torsors} need not by itself give \(e=1\).

\begin{lemma}[The common matrix]\label{unit}
For a morphism \(D_1(X_b)\to D_1(X_a)\) in the classical diagram with any retained columns, its degree-zero Betti map is an integer \(k\) and its degree-one Betti map has the form \(u^*\) for \(u\in O\). These determine the corresponding maps in every retained lisse degree zero and one. For an equivalence \(k=\pm1\) and \(u\in U\).
\end{lemma}
\begin{proof}
Use the action identifications of Lemma~\ref{degrees}. The map on the integral first cohomology preserves the Hodge filtration by compatibility with the filtered rational de Rham map and the complex period. Being real it also preserves the conjugate filtration. On the dual lattice it therefore gives a holomorphic homomorphism of the complex abelian variety, algebraic by GAGA. Its differential is rational over \(\Q\), since the dual map on invariant differentials is the map on \(\Fil^1\) supplied by the rational de Rham vertex. Every conjugate by an automorphism of \(\C/\Q\) has the same differential and hence is the same homomorphism. This descends the homomorphism to \(\Q\). For instance, the homogeneous ideal of its graph in a projective embedding over \(\Q\) is invariant degree by degree, so row reduction gives defining equations over the fixed field \(\Q\). Now apply Lemma~\ref{centralizer}.

At a lisse finite level the comparison specifies the maps on the geometric stalk. Maps of the degree sheaves on the connected open are determined there. The same argument on the inverse gives the assertion about units.
\end{proof}

Consider more generally a morphism of the two-term complexes, with maps \(k,u^*\) as in Lemma~\ref{unit}. At \(p=p_i\) for \(i\in J\), in the finite range just chosen, the square of boundaries reads
\[
                         k\partial_{X_b}=\partial_{X_a}u^* .
\]
Under \eqref{exttwo}, precomposition by \(u^*\) is the action of \(u\) on \(A[s]\). By finite injectivity and the exact local annihilator of \(\alpha_i\), we obtain
\begin{equation}\label{necessary}
       (-1)^{a_i}u\equiv(-1)^{b_i}k\pmod{\mathfrak p_i}
                        \qquad (i\in J).
\end{equation}
For a bare equivalence multiply the morphism by \(k=\pm1\) to normalize degree zero to \(1\). The new linear part is still a unit. For an algebra map the normalization holds automatically. Lemma~\ref{characters} proves necessity of \eqref{condition}.

This proof needs only the integral Betti lattice, rational filtered vertex with period, and sufficiently deep finite generic levels for the selected indices. There is no passage to a continuous second cohomology group. In particular there is no assertion that an arbitrary order-\(p\) torsor is visible modulo \(p\).

\section{Constructing one equivalence with all its paths}\label{construction}

Suppose \eqref{condition} holds. By Lemma~\ref{characters} fix \(u\in U\) with
\[
                   u\equiv(-1)^{b_i-a_i}\pmod{\mathfrak p_i}
                        \quad(i\in J).
\]
The order \(h\) of \([X_b]-u_*[X_a]\) divides \(\prod_{i\notin J}p_i\). Thus \(h\) is odd and prime to \emph{every} \(\ell\in I\), whether or not \(I\) is finite. If \(h=1\) use a torsor isomorphism with linear part \(u\). We give the construction for arbitrary \(h\) in a form also applicable to the elliptic example.

\subsection{The common pushout}

Choose an identification of the two equal pushout classes, giving a diagram over \(S\)
\begin{equation}\label{roof}
                  X_a\xrightarrow{c_a}W\xleftarrow{c_b}X_b
\end{equation}
of linear parts \(hu,h\), respectively. At every lisse vertex and on the filtered vertex over \(R[1/h]\) use the algebra equivalence
\begin{equation}\label{fraction}
                         c_a^*(c_b^*)^{-1}.
\end{equation}
Both pullbacks are equivalences there by Lemma~\ref{degrees}, since \(h\) is invertible in these coefficients. Inversion of an equivalence has a contractible space of inverse data. In particular these inverses can be used together with all natural comparison paths.

Over \(\R\) the torsors admit origins, as their classes are killed by an odd number. There is a real isomorphism \(w_\infty:X_a\to X_b\) with linear part \(u\) and \(c_b w_\infty=c_a\). Indeed an initial choice has a translation error in \(A(\R)\), adjustable by \(hA(\R)\), and \([h]\) is surjective there by \(H^1(\R,A[h])=0\). Take its equivariant Betti pullback. On the complex edge and on every finite comparison through the towers, its compatibility with \eqref{fraction} follows by precomposing in cochains with \(c_b^*\), an equivalence on those edges. This works also for the \(2\)-tower, with equivariance and without averaging at \(2\).

\subsection{The local isomorphisms}

At each \(p\nmid N\) the torsors admit integral points by Lang and smooth lifting. Choose a \(\Z_p\)-isomorphism \(w_p:X_a\to X_b\) with linear part \(u\). At \(p\mid h\) use its pullback on the completed filtered vertex and at the gauge if present. Such a gauge has no retained lisse partner. At \(p\nmid h\) the following adjustment allows us to use an actual local isomorphism at the gauge as well.

\begin{lemma}\label{adjust}
If \(p\nmid Nh\), one can choose \(w_p\) and an \(h^j\)-equivariant map \(d:W_{\Z_p}\to W'\), \(j\ge0\), with
\[
                           d c_b w_p=d c_a .
\]
Both \(d^*\) and \(c_b^*\) are equivalences on the completed Hodge and the local lisse comparison targets at \(p\).
\end{lemma}
\begin{proof}
The maps \(c_b w_p,c_a\) have the same linear part and differ by a constant in \(A(\Z_p)\). Changing \(w_p\) by a translation changes the error by \(hA(\Z_p)\). The kernel of reduction in \(A(\Z_p)\) is pro-\(p\), so multiplication by \(h\) is an automorphism there. In the finite residue group a coset modulo \(h\) has a representative killed by a power of \(h\), by primary decomposition. Lift that representative. If it is killed modulo the kernel by \(h^j\), adjust its lift by an element of the kernel to make \(h^j\) kill it exactly. The lifted class still represents the original coset. After the corresponding change of \(w_p\), push out \(W\) by \(h^j\) to kill the error. Lemma~\ref{degrees} applies to both classical targets because \(p\nmid h\).
\end{proof}

Use the gauge pullback of this adjusted \(w_p\). On its Hodge edge and its Laurent edge if retained, precompose the two maps under comparison by \((d c_b)^*\). The lemma and functoriality identify the composites as algebra maps, hence give paths before precomposition since this operation is an equivalence of mapping spaces. At the Hodge edge the filtered map so far is the restriction of \eqref{fraction}. This proof has used only functorial comparison for the local isomorphisms at the gauge vertices. In the classical diagram omit the gauges and this adjustment.

\subsection{The integral filtered map}

Put \(T_h=\{p:p\mid h,\ p\nmid N\}\). We now have the filtered map over \(R[1/h]\) and one over \(\Z_p\) for \(p\in T_h\). The remaining task is to glue them as algebra maps.

\begin{lemma}\label{square}
For fixed graded perfect complexes over \(R[t]\), mapping spectra are the homotopy pullback of the corresponding mapping spectra over \(R[1/h]\) and over the finite collection of \(\Z_p\), \(p\in T_h\), over the collection of \(\Q_p\). The same conclusion holds for mapping spaces of commutative algebras with graded perfect underlying complexes.
\end{lemma}
\begin{proof}
The difference sequence
\[
 0\longrightarrow R\longrightarrow R[1/h]\oplus\prod_{p\in T_h}\Z_p
       \longrightarrow\prod_{p\in T_h}\Q_p\longrightarrow0
\]
is exact. The intersection assertion is immediate from valuations. Lift prescribed finite principal parts by a common denominator supported in \(T_h\) and the Chinese remainder theorem. Test this sequence on mapping complexes of free graded shifts, where each relevant weight is zero or a copy of the base. Finite cones and retracts give the assertion for perfect objects. Completed comparison at a prime is computed in the same way by passing to the limit over the thickenings on each weight of each fixed tensor word. Thus no completed power series in an ungraded variable are introduced.

This gives a fully faithful symmetric monoidal functor from the graded perfect category to the pullback on the indicated bases. Full faithfulness passes to commutative algebras, since the mapping spaces for all the tensor words and the composition data agree. This proves the second assertion. In particular we have patched maps and their homotopies, without requiring any essential surjectivity statement for arbitrary objects.
\end{proof}

Over \(\Q_p[t]\), the graded commutative algebra for \(X_b\) is free on \(h^1(D_{X_b})[-1]\) after scalar change. Indeed the graded projective \(h^1\) admits a lift of its identity from this shifted generator to the complex. In characteristic zero the free algebra on these generators has exterior cohomology, so the induced algebra map is an equivalence by Lemma~\ref{degrees}. Maps out of the free algebra into \(D_{X_a}\) have component set precisely the graded linear maps on \(h^1\), by projectivity of the generators. The two prescribed maps agree on that degree, both being \(u^*\). Thus there is an algebra path on every \(\Q_p\) intersection. We need existence of a path, with no assertion that its space is contractible.

Lemma~\ref{square} now supplies the integral filtered equivalence and paths to its prescribed base changes. Restrict the latter paths to the Hodge and complex comparisons and compose with the paths above. This constructs a single equivalence of commutative cochains in \(\La[I]\). Forgetting multiplication and taking the first truncation give the other equivalences in Theorem~\ref{projection}. Together with \sect{detection} this proves the criterion.

\subsection{The full graph and scalar changes}

When all selected columns are present, \(h=1\), giving actual isomorphisms over \(S\). Any scheme isomorphism gives an equivalence of cochains. Alternatively, over the generic field an isomorphism of the varieties has a linear part in \(U\) by rigidity of maps of abelian varieties after choosing origins. That linear part descends because changing the origins changes only the translation. The resulting equality of torsor classes recovers \eqref{necessary} with \(k=1\). The proof of necessity works after every geometric shrinking, and sufficiency restricts to it.

Lemma~\ref{degrees} identifies all the graded cohomology algebras. For a fixed pair choose \(m\ne0\) with \(m\equiv(-1)^{b_i-a_i}\bmod p_i\) for all \(i\). Then \(\gcd(m,n)=1\) and \(m_*[X_a]=[X_b]\). Pullback by a morphism with multiplier \(m\) is multiplication by \(m^j\) on the identified degree \(j\). It is an equivalence after inverting \(m\), even for the symmetric monoidal localization of the original stable category. Indeed use the finite filtration by truncation triangles, then test the algebra equivalence on its underlying object. A product over the finitely many pairs suffices. This argument makes no exchange of rationalization with an infinite product. It proves the remaining assertions of Theorem~\ref{projection}.

\section{Sixty classes on one elliptic curve}\label{explicit}

Take
\[
 E:y^2=x^3-x,\qquad q=571,\qquad S=\Spec\Z[1/(2q)],
 \qquad n=11\cdot13=143 .
\]
There is a unique subgroup of \(H^1(\Q,E)[n]\) cut out by local triviality outside \(q\). It maps isomorphically onto \(H^1(\Q_q,E)[n]\), cyclic of order \(143\), as proved below. Fix a generator \(\alpha\). For \(a\in(\Z/n)^\times\), write \(X_a/S\) for a torsor with class \(a\alpha\). The generator is a choice. Changing it permutes the labels.

\begin{theorem}\label{sixty}
Among these \(120\) labelled torsors the counts in Table~\ref{counts} hold. The cochain counts apply to bare complexes and to the first extensions. Except for the row explicitly limited to bare complexes they also apply to the entire commutative algebras. On the enlarged diagram use (A) in \sect{input} for the criterion on entire cochains and (A) with (V) for the full table including truncations.
\end{theorem}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{0.78\linewidth}r@{}}
\toprule
\textbf{Equivalence test} & \textbf{Classes}\\
\midrule
Schemes over \(S\) or over \(\Q\), without a chosen action & 60\\
Full integral diagram, also on any geometric shrinking & 60\\
\addlinespace
Real integral Betti and the two finite levels at \(11,13\) & 60\\
Real integral Betti and the level at \(11\) alone & 5\\
Real integral Betti and the level at \(13\) alone & 6\\
Ordinary integral Betti and both finite levels, bare complexes & 30\\
\addlinespace
Full integral diagram with only the \(11\)-tower discarded & 6\\
Full integral diagram with only the \(13\)-tower discarded & 5\\
Full integral diagram with only the \(2\)-tower discarded & 60\\
\addlinespace
Coefficient open omitting just \(11\), just \(13\), or just \(2\) & 1 each\\
Rationalized cochains & 1\\
\bottomrule
\end{tabular}
\caption{Counts within the specified family. A finite level here is the entire generic lisse complex over \(\Q\) with coefficients \(\F_p\), compared on the geometric stalk. The four small tests have no filtered or gauge vertices. Ordinary Betti forgets conjugation there and equivariance on its edges, while keeping the full Galois action at the lisse vertices.}
\label{counts}
\end{table}

\subsection{A check of the Selmer input}

We supply the arithmetic to avoid any reliance on a database value for a Tate--Shafarevich group. In this section let \(K=\Q(i)\), \(O=\Z[i]\), \(f=(1+i)^3\). The complex multiplication character \(\psi\) over \(K\) has conductor \((f)\) and takes a prime-to-\(f\) ideal to its generator congruent to \(1\bmod f\), by \cite[\S12.3]{Rubin}. Indeed the eight \(f\)-division points consist of \(E[2]\) and the four halves of \((0,0)\), defined over \(K\). The residue units modulo \(f\) are exhausted by the four units. The preceding power of \(1+i\) cannot be the modulus since \(-1\) is \(1\) modulo that power.

Here is an exact unit calculation for the normalized value. Take the period lattice \(\Lambda=\Omega O\) for \(dx/(2y)\) and \(v=\Omega/f\). With the Eisenstein function of \cite[7.11--12, 7.15]{Rubin} we have
\[
                  L(\bar\psi,1)/\Omega=f^{-1}E_1(v;\Lambda).
\]
There is just one ray class for this modulus since \(O\) is principal and its units exhaust the residue units. In Proposition 7.15 there the ideal \(\Omega^{-1}v(f)\) is the unit ideal. The periodic odd function \(E_1\) differs from Weierstrass zeta by a real-linear function. Since \(2v\) is a nonzero half-period, the duplication formula gives
\[
        0=E_1(2v)=2E_1(v)+\frac{\wp''(v)}{2\wp'(v)}.
\]
Write \(x=\wp(v)\), \(y=\wp'(v)/2\). The double is the unique nonzero point killed by \(1+i\), namely \((0,0)\). The doubling formula on \(E\) gives \(x^2=-1\). Thus \(\wp''(v)=6x^2-2=-8\), \(y^2=-2x\), and \(E_1(v)=1/y\). The normalized value \(1/(fy)\) is nonzero and a unit at every odd place.

By \cite[Thm.~10.1]{Rubin} the group \(E(K)\) is finite. Apply Corollary 12.13 of the same source at both split places above \(13\) and Theorem 12.19 at the inert place above \(11\). These primes exceed \(7\), avoid the conductor and have good reduction with the given minimal differential. The unit calculation gives vanishing of both primary parts of the Tate--Shafarevich group over \(K\), hence over \(\Q\) by restriction and corestriction of degree two. At \(5\), counting the values of \(x^3-x\) gives eight points including infinity. Good reduction excludes rational torsion of order \(11\) or \(13\). The Selmer exact sequence gives
\begin{equation}\label{selmer}
                   \Sel_p(E/\Q)=0\qquad (p=11,13).
\end{equation}

Trial division through \(23\) verifies that \(571\) is prime. Since \(571\equiv3\bmod4\), pairing \(x\) and \(-x\) cancels the quadratic character sum and gives
\[
                \#E(\F_{571})=572=4\cdot11\cdot13 .
\]
The formal kernel at \(q\) is pro-\(q\), so the \(p\)-completion of \(E(\Q_q)\) has order \(p\) for both primes. Local duality gives the same order for \(H^1(\Q_q,E)[p^\infty]\). The principal polarization, \eqref{selmer} and Lemma~\ref{relaxation} give the asserted unique subgroup and its local isomorphism, prime by prime. The integral models exist by \sect{torsors}. This use of the relaxation lemma does not require \(571\) to be a splitting prime as in Proposition~\ref{classes}.

\subsection{One integral Betti lattice at two finite levels}

At \(p=11,13\) the commutant of \(G_{\Q}\) on \(E[p]\) is scalar. Arithmetic Frobenius at \(5\) commutes with \(i\), since \(5\) splits in \(K\), and has polynomial \(X^2+2X+5\) by the count above. Its discriminant \(-16\) is nonzero in either coefficient field. The two \(i\)-eigenlines over the algebraic closure of \(\F_p\) are exchanged by complex conjugation, which sends \(i\) to \(-i\), so they are both present. They are the two Frobenius eigenlines. A map commuting with Frobenius and conjugation is scalar. The same conclusion holds on the dual.

For a bare equivalence in the direction \(C(X_b)\to C(X_a)\), normalize the degree-zero Betti sign to \(1\). The geometric comparisons give the same normalization at each finite level. Put \(M\in\operatorname{GL}_2(\Z)\) for the degree-one Betti matrix. At \(q\) the primary groups have exponent \(p\), so Lemma~\ref{boundary} detects the local class already with \(s=p\). Naturality and the scalar commutant give
\begin{equation}\label{matrix}
                      M\equiv ba^{-1}\id\pmod p
\end{equation}
for every level tested.

With real Betti, \(M\) commutes with the involution of conjugation. This involution has eigenvalues \(1,-1\) over \(\Q\), since conjugation reverses orientation on the elliptic curve. Each eigenline carries a rank-one lattice preserved by \(M\) and \(M^{-1}\). Thus the two eigenvalues of \(M\) on these lines are signs. Opposite signs would give trace zero, impossible in \eqref{matrix} at even one of these odd primes. Hence \(M=\pm\id\), forcing one common sign.

Conversely, if \(b\equiv\epsilon a\bmod p\) for one sign \(\epsilon\) at every tested level, the difference class \([X_b]-\epsilon_*[X_a]\) has odd order \(h\) prime to those coefficients. Use \eqref{roof} with \(u=\epsilon\). The real isomorphism and \eqref{fraction} give compatible algebra equivalences on the small test. The entire construction of \sect{construction} works on every larger diagram that retains no other prime dividing \(h\). This proves the real counts \(120/2=60\), \(10/2=5\) and \(12/2=6\), and the three counts for discarded towers. For all \(120\) labels the same real two-prime test is still available after every geometric shrinking.

On the full test the common sign implies the corresponding isomorphism over \(S\). An isomorphism over \(\Q\) also requires that sign by rigidity and \(\Aut_{\Q,\mathrm{gp}}E=\{\pm1\}\). In particular no stronger separation is possible in the enlarged diagram.

\subsection{Forgetting conjugation in the small test}

By \eqref{matrix}, the determinant of \(M\) is a square modulo \(11\). It is therefore \(+1\), since \(-1\) is a nonsquare there. The ratio \(ba^{-1}\) must square to one modulo \(143\), giving \(1,-1,12,-12\). All four ratios are realized for bare complexes. For \(12\) use
\[
                M=\begin{pmatrix}12&-143\\143&-1704\end{pmatrix}.
\]
The determinant is \(-20448+20449=1\), and \(M\equiv12\id\bmod143\). Use also its negative and the two scalar sign matrices. At Betti use the chosen matrix in degree one and identities in degrees zero and two. This defines a linear equivalence by freeness of the integral cohomology. At each lisse level use pullback by a torsor morphism with integral multiplier representing the ratio modulo \(143\). Such a morphism exists by the equality of the pushout classes and gives the identity on top degree at these levels. On the geometric stalks, agreement on cohomology supplies paths of linear maps over a field. Thus the count is \(120/4=30\). Equality on cohomology does not justify paths of algebra maps in this argument.

\subsection{Actual coefficient opens}

Modulo \(13\), \(11\) has order \(12\), as \(11^6=-1\) and \(11^4\ne1\). Modulo \(11\), \(13\) has order \(10\), since it equals \(2\), with \(2^5=-1\) and \(2^2\ne1\). On the coefficient open omitting \(11\) choose \(m=11^k\) giving the ratio \(ba^{-1}\bmod13\). Then the difference \([X_b]-m_*[X_a]\) has order \(h\mid11\). Both \(m\) and \(h\) are units on this entire coefficient open. The two maps in \eqref{roof} with \(u=m\) are now equivalences on every vertex by Lemma~\ref{degrees}, so their fraction is a single algebra equivalence. Interchange \(11,13\) for the other open.

Finally \(2\) has order \(12\) modulo \(13\) by \(2^6=-1\) and \(2^4\ne1\). Its order modulo \(143\) is \(60\), and its powers never give \((-1,-1)\), as this would require exponents \(5\bmod10\) and \(6\bmod12\). Consequently the signed powers of \(2\) exhaust the \(120\) units. The corresponding single multiplier morphism is an equivalence after inverting coefficient \(2\), and likewise rationally. This finishes Theorem~\ref{sixty}.

\begin{example}[Two incompatible signs]\label{twelve}
Take \(a=1\), \(b=12\). The required signs are \(+\) at \(11\) and \(-\) at \(13\). Each column separately admits an equivalence, even with all other columns except the conflicting one present. Keeping both forbids a common equivalence already at the real two-term test. The matrix above explains why ordinary Betti alone permits a bare comparison at these finite levels.
\end{example}

\section{Products, cancellation and scope}\label{cancel}
The classical statements are independent of the additional realization
hypotheses. Throughout this section statements about cancellation or
cohomology filtrations on the enlarged diagram assume both (A) and
(V) of \sect{input}.

We return to Theorem~\ref{projection} on the full integral diagram. Put
\[
          V=h^1 C(A),\qquad U_1=V[-1],\qquad D_a=D_1(X_a).
\]
Here \(D_a\) denotes the entire two-term object, distinct from the single filtered vertex \(D_X\). All Hom groups in this section are taken in the homotopy category of the limit of the underlying stable categories.

\begin{proposition}\label{noncancel}
The objects \(U_1\) and every \(D_a\) are indecomposable. For all \(a,b\) one has
\[
      X_a\times_S A\simeq X_b\times_S A,\qquad
      D_a\oplus U_1\simeq D_b\oplus U_1 .
\]
Consequently if \(H\ne\F_2^r\) there are distinct decompositions into indecomposable objects, and tensor cancellation by \(C(A)\) fails for the entire commutative cochains.
\end{proposition}
\begin{proof}
Take \(m\) as at the end of \sect{construction}. Choose integers \(s,t\) with \(mt-ns=1\). The automorphism of \(A^2\) given by
\(\left(\begin{smallmatrix}m&s\\ n&t\end{smallmatrix}\right)\)
carries the torsor class \(([X_a],0)\) to \(([X_b],0)\), proving the scheme isomorphism. K\"unneth via the cup of pullbacks, as in Lemma~\ref{degrees}, gives the tensor assertion. In degrees zero and one the two projections identify the first truncation of the product with the pushout of \(D_a\) and \(D_1(A)\) under the unit. Indeed the natural map from this pushout is an isomorphism on degree zero and on the direct sum in degree one, vertex by vertex. The origin splits \(D_1(A)=\unit\oplus U_1\), proving the displayed direct sum assertion.

Here is the calculation needed for indecomposability. Maps between vector objects are discrete on vertices and edges, hence on the limit. In particular negative Ext groups vanish. On the full diagram such maps are detected by Betti. On the lisse columns use connectedness and on the gauges use vector faithfulness. On the filtered vertex the map is graded and torsion-free, hence detected after inverting \(t\), taking weight zero and extending to \(\C\). Lemma~\ref{unit} and the actual endomorphisms of the group thus give \(\End(U_1)=O\). The same argument gives \(\End(\unit)=\Z\). For the use of Lemma~\ref{unit} here only its proof on degree one is required. Contravariance causes no ambiguity since \(O\) is commutative.

The triangles \(\unit\to D_a\to U_1\xrightarrow{\partial_a}\unit[1]\) give an exact sequence
\begin{equation}\label{ring}
\begin{split}
 0\longrightarrow \Hom(U_1,\unit)\longrightarrow\Hom(D_b,D_a)
     &\longrightarrow R_{b,a}\longrightarrow0,\\
 R_{b,a}=\{(k,u)\in\Z\times O:\ 
      (-1)^{a_i}u&\equiv(-1)^{b_i}k\bmod\mathfrak p_i\ \text{for all }i\}.
\end{split}
\end{equation}
The right-hand map takes the degree-zero and degree-one maps. Necessity is \eqref{necessary}. Conversely the congruences give \(u_*[X_a]=k_*[X_b]\). Push out to a common torsor by \(u\) and \(k\), allowing zero multipliers as well. Naturality of the first triangles gives the boundary square \(k\partial_b=\partial_a u^*\) in the limit category. A choice of its homotopy gives a map on the fibres with the required degrees.

For the kernel, a map zero on both degrees has zero composite to \(U_1\), by applying \(\Hom(-,U_1)\) to the source triangle and using
\(\Hom(\unit,U_1)=\Hom(\unit[1],U_1)=0\).
It factors uniquely through the target unit since \(\Hom(D_b,U_1[-1])=0\). The factor vanishes on the source unit and thus comes uniquely from a map \(U_1\to\unit\), since \(\Hom(\unit[1],\unit)=0\). These vanishings follow from the vector assertion and the triangles. Compositions of two kernel maps vanish.

For \(a=b\), the quotient ring in \eqref{ring} lies in the product of two domains. Its idempotents have coordinates \(0\) or \(1\), forced equal by at least one congruence. The kernel is square-zero, so any idempotent or its complement in the kernel vanishes. This proves indecomposability of \(D_a\). The domain \(O\) proves it for \(U_1\), which differs from \(D_a\) already in degree zero.
\end{proof}

The product argument also applies to all the labels of Theorem~\ref{sixty}, using any lift of the unit ratio modulo \(143\). In both elliptic families the generic curves are generators of a single cyclic subgroup of \(H^1(\Q,E)\). Their bounded coherent derived categories are therefore equivalent by \cite[Thm.~1.1]{AKW}. The equivalence relation considered here retains arithmetic information on the cochains.

\paragraph{Interpretation.}
Cyclic twists \cite{MRS}, single-place torsors \cite{Clark}, Selmer orthogonality \cite{Creutz} and the finite first-extension calculation \cite{PS} have classical or published antecedents. The product argument is elementary torsor arithmetic. The point of the construction is to prescribe the exact set of projections detected by a common integral comparison and to realize the positive answers by algebra maps on the entire stated diagram. The obstruction already occurs on a classical subdiagram. Its persistence as an exact criterion on the larger diagram requires checking that the extra comparisons permit the positive maps. These examples become equivalent after one localization. They give neither a rational incompatibility among Frobenius operators nor a failure of descent for coherently specified morphisms.

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex developed the constructions and proofs and drafted the paper. In a separate check, Codex reconstructed the argument, identified the finite-extension theorem and proposed the finite arithmetic square. Codex revised the local hypotheses, the comparison maps and the local isomorphism argument. It also helped develop the related realization diagram.\par
\smallskip\noindent The broader comparisons remain subject to the hypotheses in Section 2.3.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}